\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Three unknowns at a node and four on its normalisation},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries Three unknowns at a node and four on its normalisation}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For equations linear in the last unknown and omitting two
geometric values of the first, the least number of unknowns
giving undecidability can rise from three to four under
normalisation.
We construct a finitely generated seminormal ring with one
closed node on its generic curve and compare it to the
regular normalisation, using ordinary integer coefficients
in both cases.
A polynomial forces the first coordinate, and matching two
branch values compares a square with a linear form.
After normalisation two units recover the same integral
quadratic relations, while a divisor argument decides the
ternary problem.
Both thresholds persist on all intermediate rings up to the
respective completions over all nonzero ideals.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Koymans and Pagano~\cite{KP22} establish undecidability
for infinite rings finitely generated over \(\Z\).
Fixing the number of unknowns gives a more sensitive
comparison of two rings with the same fraction field.
Our examples have constant ring \(\Z\) and fraction field
\(\Q(S)\). The source is the representation theorem of
Davis, Putnam, Robinson and Matiyasevich~\cite{DPR,Mat}.
The small-variable theorem of Sun and Xie~\cite{SX}
concerns integer witnesses and is independent of this
construction. A solution here may require rational
functions in \(S\).

The earlier construction in~\cite[\S168]{Full56} used
coefficients on a curve to compare two branches.
In~\cite[\S335]{Full56} the coefficients were integers,
but the ring was specified using derivative conditions.
We use only equality of two values and ordinary integer
coefficients. We then change the expansions of the same
factors to obtain a second equation on the normalisation.

\begin{definition}
Let \(F\in\Z[S]\) be primitive and squarefree and put
\[
 B=\Z[S,1/F],\quad A=\{f\in B:f(\alpha)=f(2\alpha)\},
 \qquad R^\dagger=\varprojlim_{0\ne I\subsetneq R}R/I.
\]
Here \(\alpha,2\alpha\) are algebraic, lie in distinct
Galois orbits and avoid the zeros of \(F\).
An omitted value is a first coordinate giving an empty
fibre over an algebraic closure of \(\Q(S)\).
For an effective enumeration \(W_i\) of computably
enumerable sets, \(D_*\) consists of the nonsquares
and all \(((i+n)^2+i)^2\) with \(n\in W_i\).
\end{definition}

\begin{restated}{th:jump85}
The data of Theorem~\ref{th:node85} can be chosen
so that for the very same finite birational extension
\(A\subset B\) the following holds. Use ordinary integer
coefficients in Definition~\ref{def:omit85}. The least
number of unknowns giving undecidability is three over
every \(A\subseteq D\subseteq A^\dagger\), and four
over every \(B\subseteq D'\subseteq B^\dagger\).
In each case one polynomial with affine input represents
the same computably enumerable complete set \(D_*\).
The normalisation changes the answer to the ternary
family to affirmative at every input.
\end{restated}

Figure~\ref{fig:branches85} illustrates the arithmetic of
the two preimages of the closed point. The value of the
hidden unit is allowed to differ at the two points because
it is multiplied by a vanishing factor in the visible
coordinate.
\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=2.8em,row sep=1.8em]
 \alpha\arrow[r,mapsto]\arrow[dr]&
 U=1+Lh+O(h^2)\arrow[r,mapsto]&2L^2\\
 &\text{one closed node}&\\
 2\alpha\arrow[r,mapsto]\arrow[ur]&
 U=-1+Mh^2+O(h^3)\arrow[r,mapsto]&-4M
\end{tikzcd}
\caption{At a double and a simple root of the same cubic,
division by \(h^2 U\) reads different coefficients.
Here \(L,M\) denote the local coefficients themselves.}
\label{fig:branches85}
\end{figure}

For \(L=6\) and \(M=-18\), the two readings are
\(2\cdot36=72\) and \((-4)(-18)=72\).
The residue field of the node has large degree, allowing
one such comparison to contain an entire integer system.
A single closed node may therefore give several ordinary
nodes after base change to an algebraic closure.

The result uses the two-variable procedure
in~\cite[Theorem~70.1]{Full56} and the power series
arguments in~\cite[\S457]{Full56}. Hilbert irreducibility
in the integral form of Castillo and Dietmann~\cite{CD84}
lets us prescribe residues and still choose irreducible
factors. The intermediate statement on unrestricted
bivariate equations gives equivalence to the corresponding
problem over \(\Z\), which is left open.
\section[Three unknowns at one closed node]{Three unknowns with integer coefficients at one closed node}
\label{sec:node85}

A fixed cubic in three variables on a regular punctured
line was obtained in Theorem~456.2 of~\cite{Full56} by naming
the coordinate of the line. The four-variable equation in
that theorem forces the coordinate using only ordinary
integer coefficients. We now recover the coordinate
and compare a square with a linear form in just three
variables. We make one identification on the punctured
line. Membership in the resulting ring is defined by
equality of two values alone.

Recall the computably enumerable complete set \(D_*\)
of Section~456 of~\cite{Full56}. We use only its completeness
and the fact that it meets every infinite arithmetic
progression of nonnegative integers. For definiteness, given
a standard enumeration \(W_i\) of the computably enumerable
sets, put
\[
 D_*=\{e\ge0:e\text{ is not a square}\}
       \cup\{((i+n)^2+i)^2:i\ge0,\ n\in W_i\}.
\]

\begin{definition}\label{def:node85}
Let \(S\) be an indeterminate, \(F\in\Z[S]\) primitive
and squarefree, \(K\) a number field and \(\alpha\)
an algebraic number. Assume \(\alpha,2\alpha\) are
distinct, belong to different Galois orbits over \(K\),
and are not zeros of \(F\). Write
\[
 B_K=\mathcal O_K[S,1/F],\qquad
 A_K=\{h\in B_K:h(\alpha)=h(2\alpha)\}.
\]
Put \(B=B_\Q,\ A=A_\Q\). A single closed node means
one closed singular point of the generic curve over \(K\),
with an ordinary node at every geometric point over it.
\end{definition}

\begin{theorem}\label{th:node85}
Given \(b\ge1\), one can compute data as in
Definition~\ref{def:node85} and one polynomial
\(P(e,T,X,Z)\in\Z[e,T,X,Z]\), affine in \(e\), cubic
in \(X\) and linear in \(Z\), with the following properties.
\begin{enumerate}
\item For every number field \(K\) of degree at most \(b\),
\(A_K\) is a finitely generated seminormal domain over
\(\Z\), with normalisation \(B_K\) and constant ring
\(\mathcal O_K\). Its generic curve has a single closed node.
\item For all \(e\ge0\) and all these fields,
\[
             e\in D_*\quad\Longleftrightarrow\quad
        \exists\, T,X,Z\in A_K\quad P(e,T,X,Z)=0.
\]
Every solution already belongs to \(A^3\). The equation
has a solution over \(B\) for every input, and none
over any of the indicated \(\mathcal O_K\).
\item For every nonzero proper ideal \(I\) of \(A\)
and every input there is a nonzero \(\rho\in1+I\)
giving a point over \(A[1/\rho]\).
\item The hypersurface is geometrically integral and
rational in characteristic zero. Its first coordinate
omits at least two geometric values.
\end{enumerate}
\end{theorem}

In particular the decision problem with two omitted values
and a linear last variable can change on passing from a
ring to its normalisation. The construction is uniform
over fields of bounded degree. The closed node will have
large residue degree.

\subsection{A square and a linear form}

The Davis--Putnam--Robinson--Matiyasevich theorem
\cite{DPR,Mat} gives a fixed system of integral
quadratic relations for \(D_*\). We describe the packing
since the residue field of the node is part of the construction.
Using four squares for nonnegative variables and one
variable for each arithmetic gate, take an integral
symmetric bilinear map \(\mathcal B\) and integral
vectors \(b_0,b_1\) such that
\[
 e\in D_*\quad\Longleftrightarrow\quad
 \mathcal B(x,x)=b_0+e b_1\quad\text{for some }x\in\Z^h.
\]
For example impose \(x_0^2=1\) and represent wires by
\(x_i/x_0\). Twice the multiplication relation is
\(2x_0x_k-2x_ix_j=0\). The input is fixed by
\(2x_0x_i=2e\). Addition and the output test are
homogenised with the same \(x_0\).

Write \(d_i=2^i\) for \(0\le i<h\). The sums
\(d_i+d_j\) with \(i\le j\) are distinct, including
the doubles. Choose distinct positions \(w_l\) above
all these sums, one per component of the target.
Choose an odd prime \(d\) larger than every position
used and larger than \(b\). Put
\[
 m=2^d-1,\qquad a(S)=1+mS^d,\qquad
 b_*(S)=2^d+mS^d,\qquad a(\alpha)=0.
\]
Here \(b_*(2\alpha)=0\). Both points have degree \(d\)
over \(\Q\). Indeed the reciprocal of \(\alpha\) is
a root of \(V^d+m\). If its degree were \(s<d\),
the absolute value of its rational norm raised to \(d\)
would equal \(m^s\), forcing \(m\) to be a \(d\)-th power,
contrary to \(1<m<2^d\). The degree remains \(d\) over
\(K\), by coprimality with \([K:\Q]\).

Use exponent variables \(n=(n_0,n_1,x,(y_{ij})_{i\le j})\),
where \(x\) denotes the entire vector including \(x_0\).
With \(E_i\) the standard basis and
\(\sigma(v)=\sum_l v_l\alpha^{w_l}\), put
\[
 \begin{split}
 L(n)&=\sum_i x_i\alpha^{d_i},\\
 M(n)&=\sigma(n_0b_0+n_1b_1)
     +\sum_{i\le j} y_{ij}
       \big(\alpha^{d_i+d_j}-\sigma(\mathcal B(E_i,E_j))\big).
 \end{split}
\]
If \(n_0=1,\ n_1=e\), the equality \(L(n)^2=M(n)\)
first forces \(y_{ij}=(2-\mathbf1_{i=j})x_ix_j\)
and then the quadratic system, by independence of
powers below \(d\). Conversely these choices work for
each solution of the system. Write \(D=2^d\).
For each position \(i\) of the vector \(n\), choose
integral polynomials \(L_i(S),M_i(S)\) such that
\[
 \sum_i n_i L_i(\alpha)=D L(n),\qquad
 \sum_i n_i M_i(2\alpha)=D^2 M(n).
\]
These are obtained by replacing \(\alpha^j\) by
\(S^j\) or \((S/2)^j\), respectively, after scaling.
We number all positions of \(n\) consecutively from
zero, with \(x\) starting at position two.

To control the degree of a map, take \(k\ge1\) such that
\(D_0=2d(k+1)+1\) is prime. This is effective by
Dirichlet's theorem. Define
\[
 C=1+mS(ab_*)^k,\qquad
 t=(ab_*C-1)/m,\qquad H(T)=1+mT.
\]
Thus \(t=1+(m+2)S^d+mS^{2d}+S(ab_*)^{k+1}\)
has degree \(D_0\). Modulo primes dividing \(m\)
it is \(1+2S^d+S\), and at every other prime it keeps
its leading term. The four polynomials
\(a,b_*,C,t\) are pairwise comaximal in \(\Z[S]\).
Indeed \(b_*-a=m\), and \(a\) is one modulo \(m\).
The assertions for \(C,t\) follow by their definitions.

Choose a polynomial \(f_i\) for each position of \(n\),
with the following residues, where \(h=H(t)\):
\begin{equation}\label{eq:branches85}
\begin{array}{ll}
  1+2h L_i(S) &\bmod a^3,\\
  (-1)^{\mathbf1_{i=0}}(1+2h^2 M_i(S)) &\bmod b_*^3,\\
  1 &\bmod C,\\
  1+\mathbf1_{i=0}t+\mathbf1_{i=1}t^2 &\bmod t^4 .
\end{array}
\end{equation}
We can make these primitive and irreducible with
distinct prime degrees \(p_i>b\). In fact a simultaneous
representative \(R_i\) is coprime over \(\Q\) to
\(J=a^3 b_*^3 C t^4\). For a prime \(p_i\) larger
than both degrees choose an integer \(u\) with
\[
                   f_i=R_i+(S^{p_i-\deg J}+u)J
\]
irreducible, by integral Hilbert irreducibility
\cite[Corollary~2]{CD84}. The polynomial before
specialisation is linear in \(u\) with coprime coefficients.
Primitivity follows from \(f_i\equiv1\bmod t\), since
\(t\) is nonconstant modulo every prime. Each \(f_i\)
remains irreducible over \(K\).

\subsection{Forcing the first coordinate}

Choose a prime \(\ell\mid m\) and a prime \(r\) with
\[
 r\equiv1\bmod(\ell^{b!}-1),\qquad
 r> \max\big\{ b\max_i p_i,\ bD_0+2,\ 5\big\}.
\]
Construct a monic polynomial
\[
          G(T)=T^r+H(T)Q(T),\qquad \deg Q\le r-2
\]
with \(G\equiv T^r-T\bmod\ell\), and such that
modulo a second prime \(q\nmid m\) it factors as one
linear factor and an irreducible factor of degree \(r-1\).
For the second condition put \(c=-1/m\bmod q\) and
choose a monic irreducible polynomial \(V\) of degree
\(r-1\) over \(\mathbb F_q\). The product
\((T-c+c^r/V(c))V(T)\) has value \(c^r\) at \(c\)
and has the required shape, so one can prescribe
\(Q\bmod q\). Take \(Q\equiv-T\bmod\ell\).
After Chinese remaindering, add \(\ell q u\) to \(Q\)
for a suitable integer \(u\) to make \(G(t(S))\)
irreducible over \(\Q\). Again use integral Hilbert
irreducibility, since \(t^r\) is coprime to \(H(t)\).
This also makes \(G\) irreducible over \(\Q\).
The degrees \(rD_0\) and \(r\) are coprime to
\([K:\Q]\), so both irreducibilities persist over \(K\).
The product
\[
                  F(S)=G(t(S))\prod_i f_i(S)
\]
is squarefree and primitive. For the latter assertion
use monicity of \(G\) and nonconstancy of \(t\) modulo
every prime. At both marked points \(G(t)=(-1/m)^r\).
In particular \(F\) is nonzero there.

We record some properties of the rings before proving
the forcing assertion. The minimum valuation of the
coefficients of \(F\) at every finite place of \(K\)
is zero by primitivity. Hence
\(B_K\cap K=\mathcal O_K\), by clearing denominators.
The ideal \(ab_* B_K\) is contained in \(A_K\).
Modulo it, \(B_K\) is the product of
\[
  \mathcal O_K[1/m,\alpha]\quad\text{and}\quad
  \mathcal O_K[1/m,2\alpha].
\]
Indeed \(m\) is invertible in both factors because
\((m,2^d)=1\). The displayed evaluations are injective
on the corresponding quotients by primitivity and the
degree calculation, and the inverted factors evaluate
to units. The image of \(A_K\) is the diagonal of the
second, smaller ring inside this product. In particular
the product is finite over the diagonal. Lifting module
generators proves finiteness of \(B_K\) over \(A_K\).
Artin--Tate gives finite generation. The common ideal
gives equality of fraction fields, and \(B_K\) is normal,
so it is the normalisation. If \(u\) in the fraction field
has \(u^2,u^3\in A_K\), then \(u\in B_K\) and its two
values agree by comparing their squares and cubes.
This proves seminormality.

Over \(K\), the diagonal identifies two points with
isomorphic residue fields \(K(\alpha)\). Over
\(\overline K\) the \(d\) pairs are disjoint. At each
pair the completed local ring consists of two series
with equal constant term, hence is isomorphic to
\(\overline K[[u,v]]/(uv)\). Indeed Chinese remaindering
realises arbitrary finite truncations with matching
constants, and the powers of the ideal of the pair
in the two branches give the corresponding truncations.
Outside the pairs the normalisation is an isomorphism.
Thus these nodes form one closed point over \(K\).

\begin{lemma}\label{lem:force85}
For the indicated \(K\), if \(T\in B_K\) and \(G(T)\)
is a unit, then \(T=t(S)\).
\end{lemma}
\begin{proof}
Each residue degree over \(\ell\) divides \(b!\).
Consequently \(G\) vanishes on all residue classes there,
and \(T\) cannot be a constant in \(\mathcal O_K\).
Write \(T=A_1/B_1\) in lowest terms over \(K\), of
degree \(s>0\). The polynomial \(B_1^r G(A_1/B_1)\)
has degree \(rs\), since \(G\) has no root in \(K\).
It is coprime to \(B_1\). Its zeros must be zeros of \(F\).
A root of \(f_i\) has degree at most \(b p_i<r\)
after adjoining \(K\) to \(\Q\), so cannot map to any
root of \(G\). Therefore
\[
    B_1^rG(A_1/B_1)=c_1G(t)^j,\qquad
                  c_1\in K^\times,\quad s=D_0j .
\]
The nonzero derivative numerator \(A_1'B_1-A_1B_1'\)
vanishes to order at least \(j-1\) at each root of
\(G(t)\). Hence \(rD_0(j-1)\le2D_0j-2\), forcing \(j=1\).

At a root \(\xi\) of \(G(t)\), embed \(\Q(t(\xi))\)
into \(\Q_q\) using the simple linear factor of \(G\)
and extend to an embedding of \(K(\xi)\) into
\(\overline{\Q}_q\). Adjoining \(\xi\) and \(K\)
costs local degree at most \(D_0b\).
All other roots of \(G\) have local degree \(r-1>D_0b\).
Thus \(T(\xi)=t(\xi)\). Since \(A_1-tB_1\) has degree
at most \(2D_0\) and \(\xi\) has degree \(rD_0\)
over \(K\), we get \(T=t\).
\end{proof}

\subsection{The equation and its specialisations}

Put
\[
       W=G(T)X,\quad h_T=H(T),\qquad
       J_e(T)=-3T^2+(1+6m-5e)T^3 .
\]
Our polynomial is
\begin{equation}\label{eq:node85}
 P=(W-h_T)^2(W+h_T)
      +h_T^4 W\big(T(W-h_T)+h_T J_e(T)-T^4Z\big).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{th:node85}]
The first part was proved above. Consider any \(B_K\)-point.
Since \(B_K\cap K=\mathcal O_K\), we have \(h_T\ne0\).
In the fraction field set \(U=W/h_T\). Dividing
\eqref{eq:node85} by \(h_T^3\) gives
\begin{equation}\label{eq:monic85}
 (U-1)^2(U+1)+h_T^3 U\big(T(U-1)+J_e(T)\big)
                         = h_T^2 U T^4Z.
\end{equation}
This is monic in \(U\) with constant term one. Thus
\(U\in B_K^\times\) by normality. As
\(G(T)\mid h_T U\) and \(G(T),h_T\) generate the
unit ideal by construction, \(G(T)\) is a unit.
Lemma~\ref{lem:force85} gives \(T=t\), so \(h_T=h\).

Write
\[
          U=c_0G(t)^j\prod_i f_i^{n_i},\qquad
          c_0\in\mathcal O_K^\times,\quad j,n_i\in\Z .
\]
This follows by factorisation over \(K[S]\) and the
constant ring calculation. At any zero of \(t\),
the value \(c_0G(0)^j\) equals \(1\) or \(-1\)
by~\eqref{eq:monic85}. Since \(G(0)\ne0\) is divisible
by \(\ell\), we get \(j=0,\ c_0=\pm1\).
Modulo \(t^4\) this leaves
\[
               U\equiv c_0(1+t)^{n_0}(1+t^2)^{n_1}.
\]
For \(c_0=-1\), the coefficient at \(t\) on the left
of~\eqref{eq:monic85} is \(2-4n_0\), impossible.
For \(c_0=1\), the coefficient at \(t^2\) is
\(2n_0^2+n_0-3\), forcing \(n_0=1\).
With \(U=1+t+n_1t^2+O(t^3)\), the coefficient at
\(t^3\) is
\[
           (4n_1+1)+(n_1+1)-3-6m+1+6m-5e
                           =5(n_1-e).
\]
These comparisons are valid modulo \(t^4\) even without
a separability condition on \(t\), since \(F\) is coprime
to \(t\) over \(K\), and polynomials in \(t\) of degree
below four inject into \(K[S]/t^4\).
Thus precisely \(n_0=1,n_1=e,c_0=1\) pass this test.

Conversely take any remaining integer exponents.
The left side of~\eqref{eq:monic85} belongs to \(t^4 B\)
by the same polynomial calculation. It lies in \(h^2B\)
as well. Indeed \(U-1\) is divisible by \(aC\) and
\(U+1\) by \(b_*^2\), by~\eqref{eq:branches85}.
All three factors are pairwise comaximal, and \(t\)
is coprime to \(h\) over \(\Z[S]\). Thus division by
\(h^2 U t^4\) gives \(Z\in B\), and \(X=hU/G(t)\)
belongs to \(B\). This proves solubility over \(B\)
at every input and descent of all the coordinates from
\(B_K\) to \(B\).

Both \(t\) and \(X\) have matching values at the two
marked points, namely \(t_0=-1/m\) and zero respectively.
At the first point, \((U-1)/h\) has value \(2D L(n)\).
At the second, \((U+1)/h^2\) has value \(-2D^2 M(n)\).
Here \(h\) is a local parameter at each point, and the
expansions hold also for negative exponents by inversion.
Since the second term on the left of~\eqref{eq:monic85}
vanishes after dividing by \(h^2\) and evaluating, we get
\[
          t_0^4 Z(\alpha)=8D^2 L(n)^2,\qquad
          t_0^4 Z(2\alpha)=8D^2 M(n).
\]
The equality of the two values is precisely the packed
quadratic system. This proves (ii), including the assertion
over constants since \(t\) is nonconstant.

For (iii), choose \(0\ne\eta\in I\), clear denominators
in \(B\), and multiply by \(ab_*\) so that all further
\(B\)-multiples lie in \(I\). The resulting polynomial
can be written \(v g\), with \(v\) a product of primitive
factors of \(t\) and \(g\) coprime to \(t\) over \(\Q\),
using Gauss's lemma. In particular \(vgB\subset I\).
Choose a positive integer \(M_0\in(g,t^2)\) in \(\Z[S]\)
and take \(e'\in D_*\) congruent to \(e\bmod M_0\).
Use a solution at \(e'\) with unit \(U'\). Since \(h\)
is invertible modulo \(t^2\), choose \(L_0\in\Z[S]\)
such that
\[
               h^3gL_0\equiv(e-e')(1+t)\pmod{t^2}.
\]
Then
\[
                     U=U'+t^2h^3gL_0
\]
has the required expansion at \(t\) for \(e\) through
order three, and retains all the branch comparisons
because \(U-U'\in h^3B\). It is a unit modulo \(g\)
and modulo \(v\), the latter because \(v\mid t^j\)
for some \(j\) and \(U\equiv1\bmod t\).
Multiplying the two corresponding ideal identities
shows that it is a unit modulo \(vg\). Choose a nonzero
\(\rho=UV_0\equiv1\bmod vgB\) with \(V_0\in B\).
Thus \(\rho\in1+I\). In \(B[1/\rho]\) the same formulas
give \(X,Z\), since all divisibilities just used persist.
Their values agree at the marked points, where \(\rho=1\)
because \(ab_*\mid vg\). Clearing powers of \(\rho\)
therefore puts both coordinates in \(A[1/\rho]\).

Finally the polynomial is linear in \(Z\). The possible
factors common to its coefficients divide \(h_T W T\).
At \(W=0\) the constant coefficient is \(h_T^3\),
at \(h_T=0\) it is \(W^3\), and at \(T=0\) it is
\((G(0)X-1)^2(G(0)X+1)\). Thus there is no common
factor even over \(\overline{\Q}\). Solving for \(Z\)
gives rationality and Gauss's lemma gives geometric
integrality. Every root of \(G\) is omitted. This
proves (iv).
\end{proof}

\begin{example}
For a local calculation take \(m=7,\ e=2\).
The choice of \(m\) illustrates the formulas independently
of the large degree required for the full system.
The coefficient of \(T^3\) in \(J_e\) is \(33\).
For the unit expansion \(1+t+2t^2+O(t^3)\) the cubic
coefficient test gives \(9+3-3-42+33=0\).
Changing \(n_1\) to three gives \(13+4-3-42+33=5\).
At the branches, a first coefficient \(6\) at \(U=1\)
and a second coefficient \(-18\) at \(U=-1\) give the
same value \(t_0^4 Z=72\), since \(2\cdot6^2=72\)
and \(-4(-18)=72\).
\end{example}

\section[Two variables and compatible solutions at the node]{Two variables and compatible solutions at the node}
\label{sec:comparison85}

Use \(A,B,F\) of Theorem~\ref{th:node85} over \(\Q\).
In constructing the \(f_i\) take \(p_i>2\).
All factors of \(F\) then have odd degree and stay
irreducible over every quadratic extension of \(\Q\).
For a domain \(R\) let \(R^\dagger\) denote the limit
in Definition~457.1 of~\cite{Full56}.
Here the decision problems take ordinary integer coefficients.

\begin{theorem}\label{th:comparison85}
For each \(A\subseteq D\subseteq A^\dagger\) the following
statements hold uniformly in \(D\).
\begin{enumerate}
\item For the ternary family~\eqref{eq:node85}, the solution
sets over \(A\) and \(D\) coincide.
There is a primitive irreducible \(\Phi\in\Z[S]\)
of degree greater than one with the following property.
Use the quotients of \(A\) by
\[
        A\cap\Phi^j B\quad(j\ge1),\qquad
        A\cap pB \quad(p\in\mathcal P),
\]
requiring agreement of each pair of solutions modulo
the sum of their two ideals. For a finite set of primes
\(\mathcal P\) compatible solutions exist at every input.
For any infinite \(\mathcal P\) they are precisely the
restrictions of solutions over \(A\), uniquely.
\item A bivariate polynomial has a point over \(D\)
if and only if it has one over \(A\). These decision
problems are many-one equivalent to the bivariate
problem over \(\Z\).
\item The least number of unknowns giving undecidability
for equations linear in the last variable over \(D\)
is three. With the additional requirement that the first
coordinate omit at least two geometric values, it is still
three.
\end{enumerate}
\end{theorem}

\subsection{Recognising a rational function from its reductions}

Since \(ab_*B\subset A\), the argument in
Theorem~457.2 of~\cite{Full56} gives
\(A^\dagger\subset B^\dagger\) and \(B\cap A^\dagger=A\).
Indeed every nonzero ideal of \(B\) meets \(A\)
by multiplication by \(ab_*\), and for \(0\ne v\in A\)
the contraction of \(vab_*B\) is contained in \(vA\).
Reduction modulo \(ab_*B\) proves the intersection assertion.

Choose \(\Phi=1+(S+c)F(S)\) as in the proof of
Theorem~457.7 of~\cite{Full56}. At a root \(\beta\)
of \(\Phi\) put \(S=\beta+Z_0\). As there, the powers
of \(\Phi\) in \(B\) give series over \(\Q(\beta)\),
integral away from a fixed finite set, with reductions
at every large indicated prime given by expansion of
the prime component. This applies to the contracted
ideals of \(A\) because the maps into the corresponding
quotients of \(B\) are injective and preserve agreement
modulo sums.

\begin{lemma}\label{lem:recognise85}
Suppose a compatible family of elements for the powers
of \(\Phi\) and infinitely many ideals \(pB\) has
prime components of bounded rational function degree
for infinitely many of those primes. The family comes
from one element of \(B\). For contracted ideals
of \(A\) the element belongs to \(A\).
\end{lemma}
\begin{proof}
Let the bound be \(s\). For the series \(f\) seek a
nonzero polynomial \(Q\) of degree at most \(s\)
with \([Z_0^j](Qf)=0\) for every \(j>s\).
Every minor with \(s+1\) rows and columns of this linear
system vanishes, as it does after reduction at infinitely
many places. Thus such a \(Q\) exists. The resulting
rational function \(r_\beta(S)\) has no pole at \(\beta\)
after cancellation.

At each conjugate \(\beta'\) the conjugate expression
gives the expansion from the same polynomial representatives
modulo \(\Phi^j\). At each place of the common splitting field
over almost every indicated prime both expressions
reduce to the same given rational function in \(S\),
by injectivity of expansion at their respective centres.
Hence they coincide in characteristic zero by cross
multiplication. This puts \(r_\beta\) in \(\Q(S)\).
No reduced denominator factor outside \(F\) is possible
over \(\Q\). Such a factor would remain nonconstant and
coprime to both \(F\) and the numerator at all large primes,
contrary to membership in \(\mathbb F_p[S,1/F]\).

Write \(r_\beta=g/(d_0 F^k)\) with \(g\in\Z[S]\)
and \(d_0>0\) minimal. At each level \(j\), multiplying
the component by \(d_0 F^k\) gives the class of \(g\),
by injective expansion modulo \(Z_0^j\) over \(\Q\)
and torsion freeness of \(\Z[S]/(\Phi^j)\).
At a prime dividing \(d_0\) this forces \(\bar g\)
to vanish modulo every \(\bar\Phi^j\), contradicting
minimality since \(\bar\Phi\) is nonconstant.
The prime components all agree by the same intersection
argument in \(B/pB\), as \((\bar F,\bar\Phi)=1\).
For the assertion about \(A\), the two values of this
element at \(\alpha,2\alpha\) agree after reduction at
all large indicated primes, using representatives in
\(A\). They are therefore equal.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:comparison85}(i)]
For finite \(\mathcal P\) apply Theorem~\ref{th:node85}(iii)
to the contraction of \((\Phi\prod_{p\in\mathcal P}p)B\).
The image of its denominator is invertible in each
quotient as it differs from one by a nilpotent.

For infinite \(\mathcal P\) the equation forces \(G(T)\)
to be a unit in each quotient and in the series ring.
Indeed \(G(T)\) divides \(h_T^3\), and \(G,H\)
are comaximal. Lemma~457.6 of~\cite{Full56} applied to this
unit with inverted polynomial \(F(\beta+Z_0)\) gives
a rational function over \(\overline{\Q}\). Its reductions
bound the degrees of \(G(T)\) at all large indicated primes.
Since \(G\) is monic, the degrees of the components of \(T\)
are bounded as well. Apply Lemma~\ref{lem:recognise85}
to \(T\) and to \(1/G(T)\).
The latter components agree since inversion preserves
agreement. Lemma~\ref{lem:force85} gives \(T=t\).

Now \(h=H(t)\) and \(t\) are nonzero at \(\beta\),
since their degrees are smaller than \(\deg\Phi\).
At all large indicated primes the function \(U=W/h\)
is a unit in \(\mathbb F_p[S,1/F]\), by normality and
\eqref{eq:monic85}. The same equation makes the series
for \(U\) a unit, integral away from a finite set of places.
Apply Lemma~457.6 of~\cite{Full56} again. The reductions
of \(U\) have bounded degrees, and the formulas for
\(X,Z\) give the same property for them. The recognition
lemma now recovers all coordinates in \(A\), where the
equation holds by injectivity of expansion.

Finally, a full compatible family restricts to the indicated
one. A member of \(B^\dagger\) vanishing modulo all the
primes of an infinite set is zero, by expansion at an
integer where \(F\) does not vanish, as in
Lemma~457.4 of~\cite{Full56}. This proves the assertion for
every intermediate ring.
\end{proof}

\subsection{The curves which can acquire a nonconstant point}

We need the following local observation at the finitely
many bad primes as well as the good ones. The Gauss
valuation on \(\Q(S)\) at \(p\) takes the minimum
coefficient valuation on polynomials and extends by
subtraction to fractions.

\begin{lemma}\label{lem:gauss85}
For every prime \(p\) the maps to \(B/p^jB\) induce
an embedding of \(B^\dagger\) in the valuation ring
of the Gauss completion at \(p\).
\end{lemma}
\begin{proof}
The kernels on \(B\) of reduction at precision \(j\)
are exactly \(p^jB\), by primitivity of \(F\). Suppose
a family vanishes at all these levels. Choose monic
\(g\in\Z[S]\) irreducible modulo \(p\) and coprime
there to \(F\). For every \(i\), the component in
\(B/g^iB\) is divisible by every power of \(p\).
This quotient injects into its localisation over
\(\Z_{(p)}\) by torsion freeness, and there it is
a finite free module since \(F\) is invertible modulo
\(g^i\) over \(\Z_{(p)}\). Hence the component vanishes.
For every sufficiently large prime \(q\), reduction
modulo \(q\) must now vanish modulo all powers of
\(\bar g\), a nonunit coprime to \(\bar F\).
It vanishes identically, and the preceding expansion
argument gives zero in \(B^\dagger\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:comparison85}(ii)]
Constants in \(B^\dagger\) algebraic over \(\Q\) belong
to \(\Z\) by Lemma~457.4 of~\cite{Full56} after translation.
The same argument puts all algebraic constants of its
fraction field in \(\Q\). Factor a nonzero input over
\(\Q\). A point of a rational irreducible factor either
has constant coordinates or gives an embedding of its
function field. In the latter case the factor is absolutely
irreducible, since the constant field cannot enlarge.
On a factor that splits geometrically the rational points
belong to finite intersections of conjugate components,
which can be computed directly.

Write \(C_0\) for the smooth projective model of an
absolutely irreducible component and \(\Sigma\) for the
union of the poles of the two affine coordinates on
\(C_0\). A nonconstant point in \(A^\dagger\) reduces for
every sufficiently large prime to a nonconstant separable
map from the projective line to the reduced smooth model.
Indeed, expand at an integer outside the zeros of \(F\).
One derivative of the two series has a nonzero coefficient
surviving at all large primes. The reductions are rational
functions in \(S\) regular off the zeros of \(F\) and
infinity. The normalisation and the rational coordinate
formulas may be reduced outside finitely many primes.
To see this, spread out the smooth projective model, the
two functions and their birational inverse by clearing
denominators in a finite collection of charts. Smoothness,
genus and the distinct marked poles with their orders
persist after excluding finitely many primes, using a
splitting field for the marks. The derivative ensures the
image is not confined to the finite exceptional set.

Riemann--Hurwitz forces genus zero. If \(|\Sigma|\ge3\)
the degree \(s\) of the map satisfies
\[
                s(|\Sigma|-2)+2\le\deg F+1,
\]
since the inverse image of each marked pole lies among
the punctures. Thus both coordinates have bounded
rational function degree. Lemma~\ref{lem:recognise85}
and injectivity on full families recover the point over
\(A\). The nonconstant points of \(B\) in this case
form an effective finite list, by the proof of
Theorem~139.1 of~\cite{Full56}. Alternatively, use the same
degree bound in characteristic zero. After identifying
\(C_0\) over \(\overline{\Q}\) with a line and sending
three poles to \(0,1,\infty\), enumerate their pullback
divisors of this bounded degree on the finite puncture
set. The first and last divisors determine a rational
function up to scale, and the middle one fixes that
scale. Test rationality, integrality and the two values
at the node on the resulting list.

Suppose \(|\Sigma|=2\). Over a field \(L\) of degree
at most two over \(\Q\) splitting the poles, choose a
parameter \(z\) with divisor their difference. The two
coordinate functions are Laurent polynomials
\(P_1(z),P_2(z)\) over \(L\). The nonconstant solution
gives the parameter as a rational expression in its
coordinates over \(L\). The field of fractions embeds
via expansion at a rational integer \(a_0\) with
\(F(a_0)\ne0\) into \(\Q((S-a_0))\), so we may extend
constants to \(L\) in this embedding.

For all large primes, after residue field extension,
the corresponding \(z_p\) is a rational function with
zeros and poles supported on the punctures. Indeed
a zero or pole maps to a pole of at least one coordinate.
Reduction of the Laurent series of \(z\) agrees with
expansion of \(z_p\) outside a fixed finite set, by
series division after extracting the initial powers of
\(S-a_0\). Thus \(z\) has order zero there and is a
series integral outside that finite set. By
Lemma~457.6 of~\cite{Full56}, \(z\) is a constant times
integer powers of linear factors of \(F\). The constant
term lies in \(L\), and the expression descends to
\(L(S)\) by Galois invariance of the series. Both
coordinates therefore belong to \(B\cap A^\dagger=A\)
by Lemma~457.4 of~\cite{Full56}. If the poles are conjugate,
the nontrivial conjugation of \(L\) sends \(z\) to
a constant times \(1/z\). Every factor of \(F\) stays
irreducible over \(L\), so its order in \(z\) must be
its own negative. This forces \(z\) constant.

For split poles take \(L=\Q\) and write
\[
                z=c\,G(t)^j\prod_i f_i^{n_i},
                  \qquad c\in\Q^\times .
\]
Here is a decision for the points obtained this way.
Each Gauss valuation of \(z\) equals that of \(c\).
For positive valuation sufficiently large the lowest
term of a Laurent polynomial with a pole at zero
dominates and is nonintegral. For negative valuation
of sufficiently large magnitude use a pole at infinity.
The resulting bounds are effective by comparing pairs
of terms, and force valuation zero away from primes
in the nonzero coefficients. Thus there are finitely
many possible \(c\), including signs.

For each such \(c\) only finitely many primes require
vertical integrality tests. At one of them, write the
unit part of \(z\) as a fixed rational unit times a
product of the inverted factors. After substituting
the known power of \(p\), for each coordinate take
the minimum coefficient valuation. A nonnegative
minimum needs no test. If a minimum is negative, the
residue of the unit part must be algebraic over
\(\mathbb F_p\), by reducing the scaled Laurent
polynomial. Thus the residue belongs to
\(\mathbb F_p^\times\), since it is in \(\mathbb F_p(S)\).
Compute the corresponding exponent cosets by factoring
in \(\mathbb F_p[S]\) and testing the finite constant
group, as in Lemma~70.3 of~\cite{Full56}. On each such coset
the generators along the lattice are one modulo \(p\).
Take \(u\ge1\) at least the absolute value of every
negative minimum. Multiplication of the lattice by
\(p^u\) makes every such generator one modulo \(p^u\),
by binomial expansion. Integrality is then constant
on each of the resulting finitely many cosets, by
the same coefficient bounds. These tests suffice for
membership in \(B\) because the only polynomial
denominators are factors of \(F\).

The two parameter values at the node are
\(z_0=c(-1/m)^{rj}\) and \((-1)^{n_0}z_0\).
Even \(n_0\) always passes. For odd \(n_0\) require
\(P_i(z_0)=P_i(-z_0)\) for both coordinates. These
equations have only finitely many common nonzero roots,
since two even Laurent polynomials cannot generate
\(\Q(z)\). For each rational root test for \(j\) by
a prime divisor of \(m>1\), then check the value.
All conditions are now finite unions of simultaneous
linear equalities and congruences on the exponents.
A constant parameter accepted here is harmless since
it already gives a point. The finitely many singular
points of the original affine curve can be checked
separately.

With a single pole the parameter line and the pole
are rational and the coordinates are polynomials
\(P_i(z)\in\Q[z]\). A nonconstant point gives a
parameter over every Gauss completion by
Lemma~\ref{lem:gauss85}. Its coordinates are integral
there. If \(z\notin\Q_p\), write \(z=c+p^r w\) with
\(c\in\Q_p\), \(r\in\Z\), and \(\bar w\in
\mathbb F_p(S)\setminus\mathbb F_p\), by matching
successive digits until a nonconstant residue occurs.
The process must stop since \(\Q_p\) is complete.
Then \(\bar w\) is transcendental, so integrality
forces all coefficients of \(P_i(c+p^r W)\) to be
integral by the minimum valuation test. In particular
\(c\) is a local parameter giving integral coordinates.
If \(z\in\Q_p\), use \(c=z\). At primes dividing the
denominators of the coordinate polynomials approximate
these \(c\)'s simultaneously by a rational number integral
at all other primes, by clearing prime powers and applying
the Chinese remainder theorem. This gives a point over
\(\Z\). Hence also in this last case existence descends.

For the decision comparisons, genus zero with one or
two poles over \(\Z\) is decidable by
Lemma~90.3 of~\cite{Full56} and the finite singular tests.
For the remaining components, from \(A\) to \(\Z\)
first check the effective finite list of nonconstant
points, then retain the original equation for constants.
In the reverse direction take a prime \(p\) where
every nonconstant pair on that list keeps at least one
nonconstant coordinate modulo \(p\), by reduction of
a nonzero derivative. For an input factor \(P\) use
\[
            \prod_{0\le i,j<p}P(i+pX,j+pY)=0 .
\]
Every integral point lifts, and reduction modulo \(p\)
excludes every nonconstant pair in \(A\). The descent
already proved applies also to the transformed equation.
Combine factors by products and use fixed equations
for decided cases, treating the zero polynomial directly.
This proves (ii).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:comparison85}(iii)]
For a bivariate equation \(P(x)=Q(x)y\) over \(\Z\),
take out any common factor over \(\Q\).
Its roots in \(D\) are ordinary integers, effectively
testable. A nonconstant solution on the remaining curve
requires \(Q\ne0\) and gives a rational graph with
parameter \(x\), so its points are covered by the
effective cases in (ii). Its integer points are decidable
by the same one- and two-pole procedures, or, with a
nonconstant reduced denominator, simply by Bezout:
a denominator value must divide a fixed nonzero integer.
If \(Q=0\) only a univariate test remains. For a single
unknown all roots in \(D\) are ordinary integers.
Now apply (i) and Theorem~\ref{th:node85}.
\end{proof}

\section[Two empty fibres and normalisation]{Two empty fibres and the effect of normalisation}
\label{sec:threshold85}

We first incorporate the decision argument from the
addendum to the preceding version. Let \(F\in\Z[T]\)
be primitive and nonzero, \(B=\Z[T,1/F]\), \(K=\Q(T)\)
and \(B\subseteq D\subseteq B^\dagger\). We allow
coefficients in \(B\) for the decision procedure.

\begin{definition}\label{def:omit85}
Consider one equation \(E(t,\mathbf x,y)=0\) of degree
at most one in \(y\). We require at least two distinct
values \(\alpha\in\overline K\) for which
\(E(\alpha,\mathbf x,y)=0\) has no point over
\(\overline K\). These are the omitted values of the
first coordinate. We count \(t\) and \(y\) among the
unknowns. Unused variables can be added.
\end{definition}

\begin{lemma}\label{lem:div85}
For every nonzero \(c\in B\) and \(u,v\in B^\dagger\)
with \(uv=c\), both \(u\) and \(v\) belong to \(B\).
\end{lemma}
\begin{proof}
Replace \(F\) by its squarefree part, preserving \(B\).
Choose \(a\in\Z\) such that \(F(a)c(a)\ne0\) and put
\(Z=T-a\). Write \(c=g(T)/F(T)^r\) for \(g\in\Z[T]\).
The expansion in~Lemma~457.4 of~\cite{Full56}, after translation,
embeds \(B^\dagger\) into \(\Z[1/F(a)][[Z]]\), with
\(K=\Q(T)\) relatively algebraically closed in its fraction
field and \(B^\dagger\cap K=B\). The translated polynomial
satisfies the required primitivity, squarefreeness and
constant term hypotheses.

At each prime \(p\nmid F(a)g(a)\), the two series reduce
to the expansions of the components modulo \(p\), by
compatibility modulo \((p,Z^n)\) at every \(n\). Both
are units after also inverting \(g\), since their product
is \(c\). Take \(H\) to be the squarefree part of
\(F(a+Z)g(a+Z)\). Outside finitely many primes the two
reductions are therefore units in \(\mathbb F_p[Z,1/H]\).
The two series have nonzero constant terms since their
product does. The power series statement in
Lemma~457.6 of~\cite{Full56} now writes each as a constant
times integral powers of factors of \(H\) over
\(\overline{\Q}\). They are algebraic over \(K\), hence
in \(K\), and consequently in \(B\).
\end{proof}

\begin{proposition}\label{prop:two85}
For \(P,Q\in B[X]\), the equation \(P(x)=Q(x)y\)
has a point over \(D\) if and only if it has one over \(B\).
\end{proposition}
\begin{proof}
Only descent requires proof. A root in \(D\) of any
nonzero polynomial over \(B\) belongs to \(B\), by
the relative algebraic closure and intersection above.
This treats \(Q=0\) directly, including the trivial identity.
A solution with \(Q(x)=0\) when \(Q\ne0\) allows \(y=0\).
In the remaining case cancel the gcd over \(K[X]\)
and clear denominators, giving
\(P_1(x)=Q_1(x)y\) with \(P_1,Q_1\in B[X]\) coprime
over \(K\). Any solution of the reduced equation solves
the original by the polynomial identities over \(K\).
The initial solution survives cancellation since
\(Q(x)\ne0\).

If \(Q_1\) has positive degree, Bezout gives
\(A P_1+C Q_1=c\) with \(A,C\in B[X]\) and
\(0\ne c\in B\). Hence \(Q_1(x)\mid c\) in \(B^\dagger\).
By Lemma~\ref{lem:div85}, \(Q_1(x)\in B\), so \(x\)
is algebraic over \(K\) and belongs to \(B\).
Then \(y=P_1(x)/Q_1(x)\in K\cap B^\dagger=B\).
If \(Q_1=b\) is constant and nonzero, the unit case
is immediate. Otherwise take any lift \(x_0\in B\) of
the component of \(x\) modulo \(bB\). Then
\(P_1(x_0)\in bB\), and division gives the desired point.
\end{proof}

The proposition concerns existence. For example
\(x=y\) accepts any pair of equal elements in the chosen
ring. The proof requires no algorithm for its elements.

\subsection{Empty fibres and the number of unknowns}

\begin{theorem}\label{th:threshold85}
For each primitive nonzero \(F\) and every intermediate
ring \(B\subseteq D\subseteq B^\dagger\), solubility of
the equations in Definition~\ref{def:omit85} in at most
three unknowns is decidable by the same algorithm over
all these \(D\), with coefficients in \(B\). A point
over \(D\) exists exactly when a point over \(B\) exists.

There is a fixed such \(F\) for which the corresponding
four-variable problem is undecidable over every one of
these rings, even with ordinary integer coefficients.
One fixed family with affine input has a computably
enumerable complete set of affirmative inputs throughout.
\end{theorem}
\begin{proof}
Pad to three variables \(t,x,y\), keeping \(y\) last.
Write the polynomial as
\[
       E(t,x,y)=C(t)+\sum_{i+j>0} A_{ij}(t)x^iy^j,
                           \qquad j\le1 .
\]
When the sum is empty a nonzero \(C\) can have roots
in \(D\) only in \(B\), where univariate solubility
is decided by factoring over \(K\) and testing membership
by cancellation. The zero polynomial has no omitted values.

Otherwise let \(G\in K[t]\) be the gcd of the nonzero
\(A_{ij}\), and set
\[
          H_0=\frac{\operatorname{rad}G}
                   {\gcd(\operatorname{rad}G,C)} ,
\]
where the radical is monic and squarefree. Its roots are
precisely the omitted values. Over the algebraic closure a
nonconstant polynomial in \(x,y\) has a zero, while a
nonzero constant has none. This also shows that the
condition on the input is decidable. The gcd calculation
refines the one in~\cite[(541)]{Full56} by discarding
common roots with the constant term.

Choose a primitive associate \(H\in B[t]\) of \(H_0\)
by clearing denominators and removing content. Since
\(B\) is factorial, Gauss's lemma gives \(H\mid A_{ij}\)
in \(B[t]\). Bezout over \(K\) gives a fixed nonzero
\(c\in B\) in the ideal \((H,C)\) of \(B[t]\).
Every solution therefore satisfies \(H(t)\mid c\)
in \(D\). By Lemma~\ref{lem:div85}, \(H(t)\in B\).
Since \(H\) is nonconstant, the algebraic closure
argument of Proposition~\ref{prop:two85} gives \(t\in B\).
The complementary divisor belongs to \(B\) as well.

There is an effective finite list of these \(t\).
Here we use the two-root case in the proof of
Theorem~70.1 of~\cite{Full56} and Lemma~70.2 of~\cite{Full56}, applied to
\(c=H(t)v\). To detail the use of that result, factor
\(c\) in \(B\) to get finitely many possible divisors
up to units. Write the distinct primitive irreducible
factors of \(F\) as \(f_i\). Each possibility has the
form \(H(t)=d\prod_i f_i^{m_i}\) with the two signs
included in the choice of \(d\). The cited derivative
bound gives an effective upper bound for the degree of
\(t\) as a rational function of \(T\), since \(H\)
has at least two distinct geometric roots. Substitution
bounds the degree of \(H(t)\). Orders at roots of the
distinct \(f_i\) then bound every \(m_i\), since \(d\)
is fixed. Each resulting polynomial equation over \(K\)
has only finitely many roots to test in \(B\).

For each surviving \(t\), apply Proposition~\ref{prop:two85}
to \(E(t,x,y)=0\) and run the bivariate decision algorithm
of~Theorem~70.1 of~\cite{Full56} over \(B\). The disjunction
decides the question without any presentation of \(D\).

Finally, use \(F,C_a,N\) of~Theorem~456.2 of~\cite{Full56}.
With \(X=F(t)x\) and \(Y=1+ty\), the equation
\[
                   XY(tX+Y-C_a(t)-t^Nz)-1=0
\]
has degree one in \(z\). Every root of \(F\) gives an
empty geometric fibre, since the polynomial there equals
\(-1\). There are at least two such roots, already from
\(t^2+2\). The cited construction represents a computably
enumerable complete set over \(B\) and
Theorem~457.2 of~\cite{Full56} preserves it over \(D\).
\end{proof}

\begin{example}
Consider \((t^2+2)(1+x^2)y=1\) over
\(B=\Z[T,1/(T^2+2)]\). Here \(H=t^2+2\).
Both \(t=T\) and \(t=-T\) give points with
\(x=0\) and \(y=1/(T^2+2)\).
A constant \(t\in B\cap\Q=\Z\) cannot work because
\(t^2+2\) is not an integer unit and no rational prime
was inverted. The finite-list argument need not force
a unique first coordinate.
\end{example}

This threshold concerns equations with two empty fibres
and one linear variable. The proof with one omitted
value alone would fail already for \(H(t)=t\), since
\(t\mid1\) allows infinitely many distinct powers of a
nonconstant inverted polynomial. That example is a
limitation of the proof, with no conclusion about the
decision problem in that larger class.

\subsection{One pair of rings and two exact thresholds}

\begin{theorem}\label{th:jump85}
The data of Theorem~\ref{th:node85} can be chosen
so that for the very same finite birational extension
\(A\subset B\) the following holds. Use ordinary integer
coefficients in Definition~\ref{def:omit85}. The least
number of unknowns giving undecidability is three over
every \(A\subseteq D\subseteq A^\dagger\), and four
over every \(B\subseteq D'\subseteq B^\dagger\).
In each case one polynomial with affine input represents
the same computably enumerable complete set \(D_*\).
The normalisation changes the answer to the ternary
family to affirmative at every input.
\end{theorem}
\begin{proof}
Return to the notation \(S,t,H,G\) of
Theorem~\ref{th:node85}. We will prescribe longer
expansions for the factors \(f_i\) at \(t=0\).
We do this before choosing \(G\). The three-variable
result will be unchanged, since the first four terms
stay as in~\eqref{eq:branches85}. It suffices by
Theorems~\ref{th:comparison85} and~\ref{th:threshold85}
to construct the four-variable equation on this very
normalisation.

Write the fixed quadratic system for \(D_*\) as
\(\mathcal B(v,v)=b(e)\) with \(v\in\Z^l\) and
\(b(e)\in\Z^s\). Use fresh indices \(1\le i,j\le l\)
and a formal variable \(T\). Take \(L_0>2^{l+4}+4s+20\)
and put
\[
 \begin{gathered}
 k=8L_0,\qquad N=3k,\qquad d_i=8(L_0+2^i),
       \qquad d_{ij}=d_i+d_j,\\
 c_j=8(3L_0-j)\quad(1\le j\le s),\qquad
 \sigma(w)=\sum_{j=1}^s w_j T^{c_j},\\
 h_{ij}=T^{d_{ij}}-\sigma(\mathcal B(E_i,E_j)).
 \end{gathered}
\]
Here \(E_i\) is a standard basis vector. The \(d_i\)
lie in \((k,5k/4)\), the distinct unordered sums in
\((2k,5k/2)\) and the \(c_j\) in \((5k/2,N)\).
All positions are multiples of eight. Use
\[
 \mathcal U=\{T^{d_i},T^{d_i+3}:1\le i\le l\}
                \cup\{T^3h_{ij}:i\le j\}.
\]

For the initial factors prescribe exactly \(1+t,1+t^2\)
and then ones modulo \(t^N\), in order. Adjoin one new
factor per \(u\in\mathcal U\) with residue
\(1+2u(t)+2u(t)^2\bmod t^N\), and residue one on the
other three rows of~\eqref{eq:branches85}. All these
prescriptions are legitimate by the same construction
with \(t^4\) in \(J\) replaced by \(t^N\). Use distinct
prime degrees larger than \(2,b\) and the degrees
required by interpolation. The new exponents are absent
from both linear forms at the node. The proof of
Theorem~\ref{th:comparison85} also applies since the
degrees stay odd and the extra branch values are one.

Set
\[
     X=G(T)x,\qquad Y=1+Ty,\qquad
     C_e(T)=T^3+16T^3\sigma(b(e)).
\]
The equation, with unknowns \(T,x,y,z\), is
\begin{equation}\label{eq:jump85}
              XY\big(T^3X+Y-C_e(T)-T^N z\big)=1 .
\end{equation}
It omits every root of \(G\) and is linear in \(z\).
Over \(B\) we have \(T=t\) by Lemma~\ref{lem:force85}.
Both \(X,Y\) are units, and both reduce to one modulo
\(t\). Hence they are products of powers of the \(f_i\)
alone, by the argument using \(G(0)\) in
Theorem~\ref{th:node85}. Their condition is
\begin{equation}\label{eq:cond85}
           t^3 X+Y-(XY)^{-1}\equiv C_e(t)\pmod{t^N}.
\end{equation}

We verify that the two initial factors do not supply
unintended exponents. In low degrees put
\(X=(1+t)^a(1+t^2)^b\) and \(Y=(1+t)^c(1+t^2)^d\),
where the letters in this calculation denote exponents.
The coefficients of \(t,t^2\) in
\(Y[1-(XY^2)^{-1}]\) vanish. Thus
\(a+2c=0,\ b+2d=0\), by comparing \(XY^2\) with one
through degree two. These relations make the displayed
difference vanish in all degrees below \(k\).
Consequently the coefficients at \(t^4,t^5\) of
\eqref{eq:cond85} force \(a=b=0\), and then \(c=d=0\).
The shift by three has separated the two low coefficients.

The two units now have expansions
\(X\equiv1+2p+2p^2,\ Y\equiv1+2q+2q^2\bmod t^N\),
with \(p,q\) integral linear combinations of
\(\mathcal U\) evaluated at \(t\). This follows from
the vanishing of every triple product. Comparing
coefficients over \(\Q\) gives
\[
 (1+t^3)p+2q+(t^3-1)p^2-2pq
                 \equiv8t^3\sigma(b(e))(t)\pmod{t^N}.
\]
All powers in this identity are powers of \(t\).
At \(d_i,d_i+3,d_i+6\) the linear part forces
\(p=2V+p'\), \(q=-(1+t^3)V+q'\), with
\(V=\sum_i v_i t^{d_i}\) for integers \(v_i\)
and \(p',q'\) combinations of \(t^3 h_{ij}(t)\).
Indeed for the coefficients \(a,b\) of \(p\) and
\(c,d\) of \(q\) at the first two positions the
conditions are \(a+2c=a+b+2d=b=0\).
The spacing and the degree bounds avoid any overlap.
The remaining condition is
\[
 (1+t^3)p'+2q'+8t^3(V^2-\sigma(b(e))(t))
                                    \equiv0\pmod{t^N}.
\]
Map \(t^{d_{ij}+3}\) to \(\mathcal B(E_i,E_j)\),
\(t^{c_j+3}\) to the \(j\)-th basis vector, and the
other powers to zero. This kills \(t^3h_{ij}(t)\)
by definition and \(t^6h_{ij}(t)\) by spacing, and
gives \(\mathcal B(v,v)=b(e)\).

Conversely for such a \(v\) take \(p'=0\) and
\(q'=-4t^3(V^2-\sigma(b(e))(t))\), an integral
combination of the required terms. Using the indicated
exponents gives the congruence in \(B\) itself by the
integral truncated product identities. Thus
\(x=X/G(t)\), \(y=(Y-1)/t\) and
\(z=(t^3X+Y-C_e(t)-(XY)^{-1})/t^N\) belong to \(B\).

Over \(B^\dagger\), the three units \(G(T),X,Y\)
belong to \(B\) by Lemma~\ref{lem:div85}. Since \(T\)
is algebraic over \(\Q(S)\), Lemma~457.4 of~\cite{Full56}
after translation puts it in \(B\), so \(T=t\).
The three recovery formulas give rational functions
in \(B^\dagger\), hence in \(B\) as well. This proves
the assertion throughout the indicated interval of rings.
\end{proof}

\begin{example}
The low coefficients explain why the shift in
\eqref{eq:jump85} matters. Take
\(X=(1+t)^2(1+t^2)^{-4}\) and
\(Y=(1+t)^{-1}(1+t^2)^2\). Then \(XY^2=1\), so
\(Y-(XY)^{-1}\) vanishes identically. But
\(t^3X=t^3+2t^4-3t^5+O(t^6)\), violating the
fourth coefficient condition. The first two exponent
directions therefore cannot be used to imitate a
quadratic witness.
\end{example}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}